\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.12in,top=1.06in,bottom=1.04in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath,microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{accent}{HTML}{164F61}
\definecolor{head}{HTML}{455E67}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdfauthor={Rongge Xu},
  pdftitle={A Universal Obstruction to Pivotality in Higher Fusion Categories},
  pdfsubject={Local pivotality and Morita equivalence of fusion 2-categories},
  pdfkeywords={fusion categories, higher categories, pivotal structures, condensation completion, Morita equivalence}]{hyperref}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{result}{6pt}{6pt}{\itshape}{}{\color{accent}\bfseries}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\heading}[1]{\section[#1]{\color{accent}#1}}
\makeatletter
\renewcommand\@seccntformat[1]{\textcolor{accent}{\csname the#1\endcsname.}\enspace}
\makeatother
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\T}{\mathcal T}
\newcommand{\kk}{\mathbb C}
\newcommand{\Vect}{\mathrm{Vec}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\unit}{\mathbf 1}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Bim}{Bim}
\DeclareMathOperator{\rk}{rk}
\newcommand{\Z}{\mathcal Z}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}

\begin{document}
\thispagestyle{firstpage}
\begin{center}
  {\fontsize{21}{25}\selectfont\bfseries
   A Universal Obstruction to Pivotality\\
   in Higher Fusion Categories\par}
  \vspace{9pt}
  {\large\textsc{Rongge Xu}\par}
  \vspace{3pt}
  {\small 17 December 2026\par}
\end{center}
\vspace{3pt}
\begin{list}{}{\setlength{\topsep}{4pt}\setlength{\leftmargin}{1.55em}\setlength{\rightmargin}{\leftmargin}}
\item[]\small
\textsc{Abstract.}\enspace
Fix a complex fusion category $\A$ with no pivot. For every $n\geq3$ and every complex fusion $n$-category $\C$ in the sense of Kong and Zheng, we construct a simple $(n-2)$-morphism $u$ with $\End(u)\simeq\A\boxtimes\Omega^{n-1}\C$. Thus $\End(u)$ admits no pivot. This rules out any pivotal structure inducing pivots on all such endomorphism categories, including Schaumann's in dimension three. We also show that every Morita class of complex fusion $2$-categories contains infinitely many pairwise tensor-inequivalent members with no planar pivotal structure.
\end{list}

\heading{The local obstruction}
A pivot is a monoidal natural isomorphism $\id\to(-)^{**}$. Lin and Zheng constructed a rank-$48$ fusion category over $\kk$ with no pivot \cite[Thm.~1.1]{LZ}. See also \cite[Thm.~2.1 and Rem.~2.2]{LWZ}. Chen showed that for such a category $\A$, the fusion $2$-category $\Bim(\A)$ of $\A$-$\A$ bimodule categories admits no planar pivot \cite[Thm.~A]{Chen}.

A simple object of $2\Vect$ has endomorphism category $\Vect$. In $3\Vect$, the regular module of any fusion category is a simple arrow whose endomorphisms recover that category. We transport this arrow and Chen's free bimodule along $3\Vect\boxtimes\T\simeq\T$. Kong, Zhang, Zhao and Zheng used this unit equivalence to produce condensable algebras \cite[Ex.~3.3.48]{KZZZ}.

The obstruction is \emph{local}. For a single arrow $u$, we can already rule out a pivot on $\End(u)$ before asking whether pivots on different arrows are compatible.

\lead{Conventions}
We work over $\kk$ with full algebraic condensation completion \cite[\S2.4 and Def.~3.17]{KZ}. For an arrow $u$ in a $3$-category $\T$, the tensor category $\End(u)$ consists of its $2$-endomorphisms and their $3$-morphisms, with composition as tensor product. Put $\D_x=\End(\id_x)$. We take $\Bim(\A)=\End_{3\Vect}(\A)$ with relative tensor product in composition order. Write $\Z(\A)$ for the Drinfeld center and $\A^{\mathrm{mop}}$ for $\A$ with reversed tensor product.

\begin{theorem}\label{thm:factor}
Let $x$ be any simple object of a separable $3$-category $\T$. For every fusion $1$-category $\A$ there exist a simple object $y$ and simple arrows $u\colon x\to y$ and $v\colon y\to y$ with tensor equivalences
\begin{equation}\label{eq:factor}
 \End(u)\simeq\A\boxtimes\D_x,\qquad
 \End(v)\simeq\A^{\mathrm{mop}}\boxtimes\A\boxtimes\D_x,\qquad
 \D_y\simeq\Z(\A)\boxtimes\D_x .
\end{equation}
In \eqref{eq:factor}, $\boxtimes$ is the Deligne tensor product. The arrow $u$ extends to a condensation onto $y$.
\end{theorem}

\begin{corollary}\label{cor:obstruction}
Let $\C$ be a fusion $n$-category, $n\geq3$. Take $\T=\Omega^{n-3}\C$ and $x=\unit_{\T}$, where $\Omega$ takes endomorphisms of the tensor unit and $\Omega^0\C=\C$. Then \eqref{eq:factor} holds with $\D_x=\Omega^{n-1}\C$ and $u,v$ simple $(n-2)$-morphisms. Infinitely many inequivalent simple targets $y$ occur with both $\End(u)$ and $\End(v)$ nonpivotal. In particular, no fusion $3$-category has a pivotal underlying tricategory in Schaumann's sense \cite[Def.~4.5]{S}.
\end{corollary}

\begin{corollary}[Morita classes]\label{cor:morita}
Every Morita equivalence class of complex fusion $2$-categories contains infinitely many pairwise tensor-inequivalent fusion $2$-categories admitting no planar pivotal structure.
\end{corollary}

\newpage
\heading{Transport from the Morita 3-category}
\begin{proof}[Proof of Theorem~\ref{thm:factor}]
A simple object is a nonzero indecomposable object. Since $\Hom_{\T}(x,x)$ is separable and $\id_x$ is simple, $\D_x$ is a fusion $1$-category \cite[Props.~3.7, 3.10 and 3.18]{KZ}. We need no monoidal structure on $\T$.

\lead{Two arrows in $3\Vect$}
Write $3\Vect=\Sigma^3\kk$, where $\Sigma$ denotes condensation-completed delooping. Its Morita presentation has multifusion categories as objects, finite semisimple bimodule categories as arrows, bimodule functors as $2$-morphisms and bimodule natural transformations as $3$-morphisms \cite[Cor.~3.21, Thm.~3.22 and Ex.~3.24]{KZ}. An arrow from $\B$ to $\A$ has a left $\B$-action and a right $\A$-action. Consider
\[
 r={}_{\Vect}\A_{\A}\colon\Vect\longrightarrow\A,\qquad
 M={}_{\A}(\A\boxtimes\A)_{\A}\colon\A\longrightarrow\A ,
\]
with the canonical scalar action on $r$ and the outer actions on $M$.

Left multiplication $L_a(b)=a\otimes b$ gives a tensor equivalence $\A\simeq\End(r)$, as in the calculation following \cite[Ex.~3.3.24, p.~76]{KZZZ}. Indeed, the right module constraint gives $F(b)\simeq F(\unit)\otimes b$, and a module transformation is determined by its value at $\unit$. Every morphism there extends by tensoring on the right. The associator gives $L_a\circ L_b\simeq L_{a\otimes b}$.

For $M$, Chen's calculation \cite[\S3]{Chen} gives a tensor equivalence
\[
 \A^{\mathrm{mop}}\boxtimes\A\simeq\End(M),\qquad
 a\boxtimes b\longmapsto \big(p\boxtimes q\mapsto (p\otimes a)\boxtimes(b\otimes q)\big).
\]
Evaluation at $\unit\boxtimes\unit$ is inverse on the underlying categories. Composition reverses the order in the first factor. Finally, $\End(\id_{\A})\simeq\Z(\A)$ since $\id_{\A}$ is the regular bimodule \cite[Ex.~3.44]{KZ}. Indeed, the left module constraint on $L_a$ amounts to a half-braiding on $a$.

The units in all three endomorphism categories are simple. Thus $r,M,\id_{\A}$ are simple by \cite[Prop.~3.10]{KZ}, and the simplicity of $\id_{\A}$ implies that of $\A$ by the same criterion.

\lead{Transport to $\T$}
The unit equivalence $\lambda\colon 3\Vect\boxtimes\T\simeq\T$ takes $\Vect\boxtimes x$ to $x$, since $\Vect$ represents the free generator of $3\Vect$ \cite[\S2.4]{KZ}. Put
\[
 y=\lambda(\A\boxtimes x),\qquad
 u=\lambda(r\boxtimes\id_x),\qquad v=\lambda(M\boxtimes\id_x).
\]
All three are simple by \cite[Lem.~3.49]{KZ}. For $f\colon\B\to\A$, the Hom formula in the proof of that lemma gives
\[
 \Hom_{\T}(\lambda(\B\boxtimes x),y)\simeq
 \Hom_{3\Vect}(\B,\A)\boxtimes\Hom_{\T}(x,x).
\]
Taking endomorphisms at $f\boxtimes\id_x$ gives a \emph{tensor} equivalence
\[
 \End(\lambda(f\boxtimes\id_x))\simeq\End(f)\boxtimes\D_x
\]
by \cite[Rem.~2.5]{KZ}. Composition is componentwise on pure tensors. Semisimplicity identifies the final product with the Deligne product \cite[Rem.~2.6]{KZ}. Taking $f=r,M,\id_{\A}$ gives \eqref{eq:factor} since $\lambda(\id_{\A}\boxtimes\id_x)\simeq\id_y$. The nonzero arrow $u$ extends to a condensation by simplicity of $y$ \cite[Prop.~3.11]{KZ}.
\end{proof}

\lead{Scope and precedents}
Corollary~\ref{cor:obstruction} concerns structures inducing local pivots. See \cite[Rem.~1.3.6]{GJF} on rotations, \cite[Rem.~4.9]{KZ} on unitarity and \cite[\S6]{X} on extending a pivot. Bhardwaj et al.\ observed that each nonempty component in dimension three contains infinitely many simple objects \cite[\S3.2]{BDSY}. Chen's example lies in the Morita class of $2\Vect$ \cite[Cor.~3.1]{Chen}.

\newpage
\heading{Pivotal structures and Morita classes}
\lead{A family of obstructions}
Fix a fusion category $\A$ with no pivot \cite[Thm.~1.1]{LZ}. For any fusion category $\B$, the tensor functor $i\colon\A\to\A\boxtimes\B$, $a\mapsto a\boxtimes\unit$, is fully faithful since $\End_{\B}(\unit)=\kk$. Via the canonical monoidal comparison $i(a)^{**}\simeq i(a^{**})$, a pivot on the product would therefore restrict to a pivot on $\A$ \cite[\S3]{Chen}.

For any $\T,x$ as in Theorem~\ref{thm:factor}, apply it to $\A_m=\A\boxtimes\Vect_{\mathbb Z/m}$ for $m\geq1$, obtaining $u_m\colon x\to y_m$ and $v_m\colon y_m\to y_m$. Both endomorphism categories contain $\A$ as a tensor factor, so neither admits a pivot. Moreover,
\begin{equation}\label{eq:rank}
 \rk(\D_{y_m})=m^2\,\rk(\Z(\A))\,\rk(\D_x).
\end{equation}
Indeed, centers preserve Deligne products \cite[Cor.~3.46]{KZ}. A half-braiding in $\Vect_{\mathbb Z/m}$ gives a degree-preserving $\mathbb Z/m$-action, so the simples of its center are indexed by a degree and a character. This gives \eqref{eq:rank} by \eqref{eq:factor}. The distinct ranks separate the $y_m$ up to equivalence.

\begin{proof}[Proof of Corollary~\ref{cor:obstruction}]
The category $\C$ is the endomorphism $n$-category of the generator of the separable $(n+1)$-category $\Sigma\C$. Iterating \cite[Props.~3.7 and 3.10]{KZ} gives a separable $\T=\Omega^{n-3}\C$ with simple unit $x$. Apply the preceding construction with $\D_x=\Omega^{n-1}\C$. For $n=3$, Schaumann requires pivotal Hom bicategories \cite[Def.~4.5(i)]{S}. The pivotal $2$-isomorphism has identity object components \cite[Defs.~A.7(iv)--(v) and A.12]{S}, so it would induce an ordinary pivot on $\End(u_m)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:morita}]
Let $\B$ be a fusion $2$-category. The generator $x$ of $\T=\Sigma\B$ is simple since $\End_{\T}(x)\simeq\B$ has simple unit. At $y_m=\lambda(\A_m\boxtimes x)$ the Hom formula in the proof of Theorem~\ref{thm:factor} respects composition and units \cite[Rem.~2.5]{KZ}, giving a monoidal $2$-equivalence
\[
 \B_m:=\End_{\T}(y_m)
 \simeq\End_{3\Vect}(\A_m)\boxtimes\End_{\T}(x)
 \simeq\Bim(\A_m)\boxtimes\B.
\]
Since $y_m$ is simple, $\B_m$ is fusion \cite[Props.~3.10 and 3.18]{KZ}. The regular module $r_m\colon\Vect\to\A_m$ puts $\Vect$ and $\A_m$ in the same component of $3\Vect$. Hence $\Sigma\Bim(\A_m)\simeq\Sigma(2\Vect)$ by \cite[Cor.~3.13]{KZ}, so stacking with $\Bim(\A_m)$ preserves the Morita class of $\B$ \cite[Thm.~3.22]{KZ}.

The free $\A_m$-bimodule $M_m=\A_m\boxtimes\A_m$ gives $v_m\simeq M_m\boxtimes\unit_{\B}$. A planar pivot on any strictification would induce a pivot on $\End_{\B_m}(v_m)$ \cite[Def.~2.2.1]{DR}, a contradiction. Finally, $\Omega\B_m=\D_{y_m}$, so \eqref{eq:rank} distinguishes the $\B_m$ up to tensor equivalence.
\end{proof}

\begingroup\small\linespread{1}\selectfont
\renewcommand{\refname}{\color{accent}References}
\phantomsection\pdfbookmark[1]{References}{biblio}

\endgroup

\begin{thebibliography}{KZZZ}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\bibitem[BDSY]{BDSY} L. Bhardwaj, T. D\'ecoppet, S. Sch\"afer-Nameki and M. Yu. \emph{Fusion $3$-categories for duality defects}. \arxiv{2408.13302v3}.
\bibitem[Ch]{Chen} Q. Chen. \emph{Pivotal and spherical structures on fusion $2$-categories}. \hexagon{2612.01769v1}.
\bibitem[DR]{DR} C. L. Douglas and D. J. Reutter. \emph{Fusion $2$-categories and a state-sum invariant for $4$-manifolds}. \arxiv{1812.11933}.
\bibitem[GJF]{GJF} D. Gaiotto and T. Johnson-Freyd. \emph{Condensations in higher categories}. \arxiv{1905.09566v3}.
\bibitem[KZ]{KZ} L. Kong and H. Zheng. \emph{Categories of quantum liquids I}. \arxiv{2011.02859v6}.
\bibitem[KZZZ]{KZZZ} L. Kong, Z.-H. Zhang, J. Zhao and H. Zheng. \emph{Higher condensation theory}. \arxiv{2403.07813v3}.
\bibitem[LWZ]{LWZ} H. Lin, Y. Wang and H. Zheng. \emph{Pivotal and spherical structures on fusion categories}. \arxiv{2612.20813}.
\bibitem[LZ]{LZ} H. Lin and H. Zheng. \emph{Fusion categories without pivotal structures}. \arxiv{2612.20629}.
\bibitem[S]{S} G. Schaumann. \emph{Pivotal tricategories and a categorification of inner-product modules}. \arxiv{1405.5667}.
\bibitem[X]{X} R. Xu. \emph{What survives condensation?} \hexagon{2612.02059v1}.
\end{thebibliography}
\end{document}